\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,booktabs}
\usepackage[left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Invariant subspaces for hyponormal operators},
  pdflang={en},
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Operator theory on complex Hilbert spaces},
  pdfkeywords={Invariant subspaces, hyponormal operators, hyperinvariant subspaces, rational cyclicity, perturbation determinants}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\F}{\mathcal F}
\newcommand{\Q}{\mathcal Q}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dm}{\,dm}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{ran}

\newcommand{\comm}{\{T\}'}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\begin{document}
\begin{center}
{\LARGE\bfseries Invariant subspaces for hyponormal operators\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}\par}
\vspace{5pt}
{\small
\textsuperscript{1}Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\par
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\par\smallskip
\textsuperscript{2}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\par
Corresponding author\enspace \href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
We prove that every bounded hyponormal operator on an infinite-dimensional complex Hilbert space has a nontrivial closed invariant subspace. If the operator is rationally cyclic or its self-commutator has rank one, we obtain a nontrivial hyperinvariant subspace. The stronger result follows from a growth bound on a perturbation determinant. This bound allows us to control a Schur complement at two radii through the change in a single rescaled diagonal entry. A local solvability argument and potential theory in four real variables yield a set of positive area where this change is small at every sufficiently fine dyadic scale. In the proof of hyperinvariance we select separated squares to construct nonzero vectors \(v,y\) such that \(\ip{Sv}{y}=0\) whenever \(ST=TS\). A Lean formalization accompanies the proofs of the three main theorems.
\end{abstract}

\smallskip
\noindent\textbf{Keywords}\quad Hyponormal operators, invariant subspaces, hyperinvariant subspaces, rational cyclicity, perturbation determinants.\par
\smallskip
\noindent\textbf{Mathematics Subject Classification (2020)}\quad Primary 47A15, secondary 47B20, 47B10.\par

\section{Introduction}

Let \(T\) be a bounded operator on an infinite-dimensional complex Hilbert space \(\HH\). When \(T^*T=TT^*\), the spectral theorem gives a nontrivial closed invariant subspace. Does such a subspace still exist if we replace equality by \(T^*T\ge TT^*\)?

This is the invariant subspace problem for \emph{hyponormal} operators. In 1977 Clancey \cite[p.~31]{Clancey} recorded the question even when the self-commutator \(T^*T-TT^*\) has rank one. The counterexample on \(\ell^2\) in \cite{Claude}, discussed in \cite{Tao}, concerns the unrestricted problem. Our proof is independent of that construction. We prove that positivity of the self-commutator suffices.

\begin{theorem}\label{thm:main}
Every bounded hyponormal operator on an infinite-dimensional complex Hilbert space has a nontrivial closed invariant subspace.
\end{theorem}

Our proof gives a stronger conclusion for two classes of operators. Write
\[
 \comm=\{S\in\mathcal L(\HH):ST=TS\}.
\]
A closed subspace is \emph{hyperinvariant} for \(T\) if it is invariant under every \(S\in\comm\). We say that \(T\) is \emph{rationally cyclic} if, for some \(x\in\HH\), the vectors \(f(T)x\) with \(f\) rational and with poles off \(\sigma(T)\) are dense in \(\HH\). Restricting \(f\) to polynomials gives ordinary cyclicity.

\begin{theorem}\label{thm:hyper}
Let \(T\) be a bounded hyponormal operator on an infinite-dimensional complex Hilbert space. Suppose that \(T\) is rationally cyclic or that \(T^*T-TT^*\) has rank one. There are nonzero vectors \(v,y\in\HH\) such that
\[
                     \ip{Sv}{y}=0\qquad(S\in\comm).
\]
In particular, \(\overline{\comm v}\) is a nontrivial hyperinvariant subspace of \(T\).
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:main} from Theorem~\ref{thm:hyper}]
If \(T\) has a cyclic vector, Theorem~\ref{thm:hyper} applies and \(T\in\comm\). Otherwise, for any \(v\ne0\), the closed subspace \(\overline{\{p(T)v:p\in\C[z]\}}\) is nonzero, proper and \(T\)-invariant.
\end{proof}

\subsection{From spectral conditions to cyclicity}

An operator is subnormal if it admits a normal extension. Brown \cite{Brown78} settled the invariant subspace problem for this class in 1978. In 1984 Putinar proved that every hyponormal operator is subscalar, that is, similar to the restriction of a generalized scalar operator to an invariant subspace. He asked whether this model would allow one to adapt Brown's method \cite[p.~394]{Putinar}.

Brown's thick spectrum theorem of 1987 \cite{Brown87} gives an invariant subspace for a hyponormal operator \(T\) under a condition on \(K=\sigma(T)\). Write \(R(K)\) for the uniform closure in \(C(K)\) of the rational functions with poles off \(K\). Brown's condition is \(R(K)\ne C(K)\). More recently, M\"uller and Tomilov \cite{MT} showed that it suffices for \(K\) to contain the boundary of its convex hull. For hyponormal operators this is the boundary of the numerical range. Thus a counterexample would have to satisfy both
\[
        R(K)=C(K) \qquad\text{and}\qquad
        \partial\operatorname{conv} K\not\subseteq K .
\]
See also Lauric \cite[Proposition~10]{Lauric} for further restrictions.

For rationally cyclic subnormal operators, the existence of a nontrivial hyperinvariant subspace follows from Thomson's work \cite{Thomson} (see \cite[Corollary~V.4.7]{Conway}). Theorem~\ref{thm:hyper} extends this result to hyponormal operators. On a separable Hilbert space, Clemente and Gallardo-Guti\'errez \cite{CG} proved hyperinvariance for nonscalar hyponormal operators that are trace class perturbations of tridiagonal operators. Our argument leaves open the question of hyperinvariance for an arbitrary nonscalar hyponormal operator.\footnote{Liu and Mecheri \cite{LM} identified a gap in \cite{Mech22}. The first step in the proof of \cite[Theorem~2.2]{Mech25} infers that \(S=T+N\) is spectral in the sense of Dunford. Take \(T\) to be the unilateral shift of multiplicity one and \(N=0\). The hypotheses hold, but spectrality would imply normality by Radjabalipour \cite[Corollary~3]{Radja}. This example concerns only that step of the proof.}

\subsection{Idea of the proof}

If \(T\) had no nontrivial invariant subspace, \emph{every} nonzero vector would be cyclic. What can one deduce from \emph{one} cyclic vector? By the Berger--Shaw theorem \cite{BS}, even rational cyclicity makes the self-commutator \(C=T^*T-TT^*\) trace class. A closer look at the compressions used to estimate the trace yields a bound on a perturbation determinant.

Write \(A_a=aI-T\) and \(D=C^{1/2}|_{\overline{\ran C}}\), so that \(C=DD^*\). We describe the argument for \(C\ne0\). Fix a unit vector \(e\in\overline{\ran C}\) and put \(\xi=De\ne0\). To measure how well one can solve \(A_a u=x\) at scale \(r>0\), set
\[
 d_{a,r}(x)^2=\min_{u\in\HH}\big(\norm{x-A_a u}^2+r^2\norm{u}^2\big).
\]
For \(x=\xi\), the error determines one diagonal entry of the operator \(J_r(a)\) below.
\begin{equation}\label{eq:J}
 J_r(a)=I+D^*(A_aA_a^*+r^2 I)^{-1}D,\qquad
 b_r(a)=r^2\ip{J_r(a)e}{e}=r^2+d_{a,r}(\xi)^2 .
\end{equation}

Compare the unilateral shift of multiplicity one with the direct sum of two copies of that shift. In both cases \(C\) is a finite rank projection and \(A_0A_0^*\) vanishes on its range. The corresponding determinants at the origin are
\[
                1+r^{-2}\qquad\text{and}\qquad (1+r^{-2})^2 .
\]
Only the first is \(O(r^{-2})\) as \(r\downarrow0\). Yet rational cyclicity alone gives \(\det J_r(a)\le1+\norm{T}^2/r^2\) for every \(a\), even when \(C\) has infinite rank (Lemma~\ref{lem:det}). In rank one the bound is immediate. Theorem~\ref{thm:criterion} yields the orthogonal pair in Theorem~\ref{thm:hyper} from the trace class condition and the bound \(\det J_r(a)\le 1+\Lambda/r^2\) for \(a\in\C\) and \(0<r\le1\).

Nakamura \cite[Theorem~3]{Nak} used the principal function to find invariant subspaces for pure hyponormal operators with trace class self-commutator. His criterion requires a potential of this function to be uniformly bounded on a vertical line with spectral points on both sides.

We work directly with the perturbation determinant, comparing its values at two radii about the same centre. In rank one the scalar \(b_r\) determines \(r^2J_r\). In higher rank let \(K_r\) be the Schur complement of the entry \(\ip{J_re}{e}\) in \(J_r\). A reflection argument gives the scalar inequality on the left below. Factoring the determinant then gives the operator bounds on the right (Lemma~\ref{lem:reflect}).
\[
   r^2\det J_r\le R^2\det J_R\quad\Longrightarrow\quad K_R\le K_r\le\frac{b_R}{b_r}K_R,\qquad 0<r\le R .
\]
Thus, wherever \(b_r\) decreases slowly, one scalar estimate controls all the remaining directions.

Where can one find such centres? Putnam's inequality \cite{Putnam} gives \(\operatorname{Area}(\sigma(T))\ge \pi\norm{C}\). Thus \(\sigma(T)\) has positive area. We need slow decrease at the \emph{same centres at all sufficiently small dyadic scales}. Sets of positive area chosen separately at each scale can have empty intersection.

Arguing by contradiction, suppose that \(\comm\) acts transitively, so that every nonzero vector has dense orbit under \(\comm\). Then \(d_{a,r}(\xi)\) tends to zero at each centre, but its \(L^2\) norms on any disk meeting the spectrum cannot be summable over dyadic radii. Otherwise a Cauchy integral of the approximate solutions would contradict transitivity (Section~\ref{sec:cyclic}).

Regarding \(r\) as the modulus of a second complex variable \(w\), we show that \(-\log b_{|w|}(a)\) is superharmonic off the plane \(w=0\). The part of its Riesz measure carried by this plane determines the limit of the dyadic increments almost everywhere. The divergence just described forces this limit to be arbitrarily small on sets of positive area. For any \(\eps>0\) we obtain a single compact set \(E\subset\sigma(T)\) of positive area on which \(b_{r/2}\ge e^{-\eps}b_r\) for every sufficiently small dyadic \(r\) (Corollary~\ref{cor:slow}).

On this set we use a correction to the first vector and a local average for the adjoint equation (Sections~\ref{sec:schur} and~\ref{sec:local}). A stopping rule determines how small the next squares must be. Translating a finite grid in each parent square allows us to keep the new centres separated while retaining a nonzero average. The same choices give norm convergence of both sequences. Their nonzero limits \(v,y\) satisfy \(\ip{Sv}{y}=0\) simultaneously for all \(S\in\comm\), contradicting the density of \(\comm v\) (Sections~\ref{sec:select} and~\ref{sec:end}).

\smallskip
\noindent\emph{Formal verification.}
Theorems~\ref{thm:main}, \ref{thm:hyper} and~\ref{thm:criterion} have proofs in Lean. Appendix~\ref{sec:formal} identifies the formal statements and explains where the two arguments take different routes.

\section{A determinant criterion}\label{sec:criterion}

We use inner products linear in the first variable. Put \(\F=\overline{\ran C}\) and \(D=C^{1/2}|_{\F}\colon\F\to\HH\), so \(DD^*=C\). Write
\[
 X_a=A_a^*A_a,\qquad Y_a=A_aA_a^*,\qquad X_a=Y_a+C.
\]
At a fixed centre we often omit the subscript \(a\). Scalars added to operators stand for the corresponding multiples of the identity. If \(C\) is trace class, \(D\) is Hilbert--Schmidt and \(J_r-I\) is trace class. We use the Fredholm determinant, including its multiplicativity and continuity in trace norm \cite{Simon}. For a positive trace class operator \(B\) on a Hilbert space \(\mathcal K\), we will also use
\[
 \det_{\mathcal K}(I+B)
    =\lim_{F}\det_{P_F\mathcal K}\big(I_{P_F\mathcal K}+P_FB|_{P_F\mathcal K}\big),
\]
where \(P_F\) projects onto the span of a finite subset \(F\) of any orthonormal basis. Indeed, \(P_F\to I\) strongly as \(F\) increases by inclusion. Finite rank approximation then gives \(\norm{P_FBP_F-B}_1\to0\). This description works without separability.

\begin{theorem}\label{thm:criterion}
Let \(T\) be a nonscalar bounded hyponormal operator on an infinite-dimensional complex Hilbert space. Suppose that \(C\) is trace class and that for some \(\Lambda\ge0\)
\begin{equation}\label{eq:det}
        \det J_r(a)\le 1+\Lambda/r^2\qquad(a\in\C,\ 0<r\le1).
\end{equation}
Then there exist nonzero \(v,y\in\HH\) such that \(\ip{Sv}{y}=0\) for every \(S\in\comm\).
\end{theorem}

The identity \(\det(I+UV)=\det(I+VU)\) for Hilbert--Schmidt factors gives
\[
  \det_{\F} J_r(a)=\det_{\HH}\big((X_a+r^2 I)(Y_a+r^2 I)^{-1}\big).
\]
In particular, this perturbation determinant depends only on \(DD^*=C\). Its connection with the principal function goes back to Carey and Pincus \cite{CP}. Nakamura \cite[pp.~2--3]{Nak} used the associated integral representation to compare the self-commutator with \(Y_a\). We will compare the determinants at two positive radii directly.

The next lemma gives both the growth bound \eqref{eq:det} and the comparison at two radii for a rationally cyclic operator.

\begin{lemma}\label{lem:det}
If \(T\) is hyponormal and rationally cyclic, then \(C\) is trace class and, at every \(a\in\C\),
\begin{equation}\label{eq:cycdet}
  1\le\det J_r(a)\le 1+\norm{T}^2/r^2,\qquad
  r^2\det J_r(a)\le R^2\det J_R(a)\quad(0<r\le R).
\end{equation}
\end{lemma}
\begin{proof}
The trace assertion is part of the Berger--Shaw theorem \cite{BS}. We include the compression argument because it gives both bounds in \eqref{eq:cycdet}.

Let \(x\) be rationally cyclic. We may choose a sequence \(p_j/s_j\) of rational functions, with \(s_j\) nonvanishing on \(\sigma(T)\), such that the vectors \(p_j(T)s_j(T)^{-1}x\) are dense. Indeed, for each fixed bound on both degrees the vector depends continuously on the coefficients on the admissible set, a separable metric space. Take
\[
 q_n=\prod_{j=1}^n s_j,\qquad m_n=\deg q_n+n,\qquad
 E_n=\{p(T)q_n(T)^{-1}x:\deg p\le m_n\}.
\]
Multiplying a numerator by \(s_{n+1}\) gives \(E_n\subseteq E_{n+1}\). For fixed \(j\) and all sufficiently large \(n\ge j\) the polynomial \(p_jq_n/s_j\) has degree at most \(m_n\). Thus \(\bigcup_n E_n\) is dense. Moreover \(E_n+TE_n\) is spanned by \(E_n\) and the single vector \(T^{m_n+1}q_n(T)^{-1}x\).

Let \(P=P_n\) denote the orthogonal projection onto \(E_n\), \(Q=I-P\) and \(A_n=PA|_{E_n}\). Then \(QAP=-QTP\) has rank at most one. The terms involving only \(A_n\) cancel in the trace, giving
\[
   \Tr(PCP)=\norm{QAP}_2^2-\norm{PAQ}_2^2\le\norm{T}^2 ,
\]
where \(\norm{\cdot}_2\) is the Hilbert--Schmidt norm. Since \(P_n\uparrow I\) and \(C\ge0\), it follows that \(\Tr C\le\norm{T}^2\).

On \(E_n\) write the compressions as
\[
 X_n=A_n^*A_n+v_n\otimes v_n,\qquad
 Y_n=A_nA_n^*+W_n W_n^* ,
\]
where \(W_n=PAQ\colon Q\HH\to E_n\) and \(v_n\otimes v_n=(QAP)^*QAP\), with \(\norm{v_n}\le\norm{T}\). Here \((v\otimes v)u=\ip{u}{v}v\). Since \(X_n-Y_n=PDD^*P|_{E_n}\), the identity \(\det(I+UV)=\det(I+VU)\) gives
\begin{equation}\label{eq:finite}
 \begin{split}
 d_n(r)&=\det\big(I+D^*P(Y_n+r^2)^{-1}PD\big)
             =\frac{\det(X_n+r^2)}{\det(Y_n+r^2)}\\
       &=\frac{1+\ip{(A_n^*A_n+r^2)^{-1}v_n}{v_n}}
                    {\det\big(I+W_n^*(A_nA_n^*+r^2)^{-1}W_n\big)}.
 \end{split}
\end{equation}
The first expression for \(d_n(r)\) is at least one because the perturbation is positive. In the last equality the unperturbed determinants cancel. The denominator is at least one and increases as \(r\) decreases, by positivity and determinant monotonicity. The numerator is at most \(1+\norm{T}^2/r^2\), and multiplying it by \(r^2\) gives an increasing function of \(r\). Consequently \(1\le d_n(r)\le1+\norm{T}^2/r^2\) and \(r^2d_n(r)\le R^2d_n(R)\) for \(r\le R\).

For fixed \(r>0\), extend the compressed resolvent by zero on \(E_n^\perp\). Then
\[
 R_n=P_n(Y_n+r^2)^{-1}P_n
    =(P_nYP_n+r^2 I)^{-1}-r^{-2}(I-P_n).
\]
Thus \(R_n\to R=(Y+r^2)^{-1}\) strongly by continuous functional calculus and \(\norm{R_n}\le r^{-2}\). Approximating \(D\) in Hilbert--Schmidt norm by finite rank operators gives
\[
 \norm{D^*(R_n-R)D}_1\le\norm{D}_2\,\norm{(R_n-R)D}_2\longrightarrow0.
\]
Consequently \(d_n(r)\to\det J_r\), which proves both assertions.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{thm:hyper} from Theorem~\ref{thm:criterion}]
A rationally cyclic operator on \(\HH\) cannot be scalar, and Lemma~\ref{lem:det} gives \eqref{eq:det}. If \(C\) has rank one, choose a unit vector \(e\) spanning \(\F\) and put \(\xi=De\). Then
\[
        \det J_r(a)=1+\ip{(Y_a+r^2)^{-1}\xi}{\xi}
                    \le 1+\norm{\xi}^2/r^2 .
\]
In both cases apply Theorem~\ref{thm:criterion}. The closure of \(\comm v\) contains \(v\), is contained in \(y^\perp\), and is invariant under the unital algebra \(\comm\).
\end{proof}

The trace estimate also helps distinguish the example in \cite[Section~4]{Claude} from the operators considered here. That operator is a norm limit of infinite amplifications of finite matrices. For each approximant the essential norm of its self-commutator equals the norm, since every finite block occurs with infinite multiplicity. This equality passes to the limit. If the limit were hyponormal, the absence of invariant subspaces would make every nonzero vector cyclic and Lemma~\ref{lem:det} would make its self-commutator compact. Its norm would then be zero, contradicting the spectral theorem.

\section{Transitivity and the local equation}\label{sec:cyclic}

We now prove Theorem~\ref{thm:criterion}. If \(C=0\), the spectral theorem gives a nontrivial spectral projection since \(T\) is nonscalar. By Fuglede's theorem this projection commutes with every member of \(\comm\). Choose \(v\ne0\) in its range and \(y\ne0\) in its kernel.

Assume henceforth that \(C\ne0\). If the conclusion fails, then the unital algebra \(\comm\) is transitive, that is,
\begin{equation}\label{eq:cyclic}
                  \overline{\comm x}=\HH\qquad(0\ne x\in\HH).
\end{equation}
Indeed, a proper orbit closure would have a nonzero orthogonal vector. Both \(\ker A_a\) and \(\overline{\ran A_a}\) are hyperinvariant. Since \(A_a\ne0\), the first is zero and the second is \(\HH\). Thus \(A_a\) and \(A_a^*\) are injective for every \(a\).

The spectrum \(\Sigma=\sigma(T)\) has at least two points. Indeed, if \(S\) is hyponormal, then
\[
 \norm{Sx}^2\le \norm{S^*Sx}\norm{x}\le\norm{S^2x}\norm{x}.
\]
Logarithmic convexity gives \(\norm{Sx}^n\le\norm{S^nx}\) for unit \(x\), so the spectral radius of \(S\) equals its norm. Applying this to each \(A_a\) proves the assertion.

On \(\C\) we use \(dm=dA/\pi\), with \(dA\) planar Lebesgue measure. All vector integrals are Bochner integrals. No separability of \(\HH\) is needed. The continuous vector fields below have separable range, as do their pointwise limits, and multiplication by measurable scalar functions preserves strong measurability.

Completing the square gives
\begin{equation}\label{eq:min}
 \begin{split}
 F_{a,r}&=r^2(Y_a+r^2)^{-1},\qquad u_{a,r}(x)=(X_a+r^2)^{-1}A_a^*x,\\
 d_{a,r}(x)^2
 &=\min_{u\in\HH}\big(\norm{x-A_a u}^2+r^2\norm{u}^2\big)
   =\ip{F_{a,r}x}{x}.
 \end{split}
\end{equation}
The minimizer is \(u_{a,r}(x)\) and its residual is \(F_{a,r}x\), since \(A_a(X_a+r^2)^{-1}A_a^*=Y_a(Y_a+r^2)^{-1}\). Thus \(d_{a,r}\) is a norm, bounded above by the Hilbert space norm and increasing in \(r\).
As \(Y_a\) is injective, \(F_{a,r}\to0\) strongly when \(r\downarrow0\).

\begin{lemma}\label{lem:local}
Assume \eqref{eq:cyclic} and let \(\lambda\in\Sigma\). If \(G\) is \(\HH\)-valued and analytic on a neighbourhood of \(\lambda\) and \((wI-T)G(w)=x\) there, then \(x=0\).
\end{lemma}
\begin{proof}
Hyponormality gives \(\norm{(\bar w I-T^*)G(w)}\le\norm{x}\). Fix a circle \(|w-\lambda|=r\) whose closed interior lies in that neighbourhood. Since \(\bar w=\bar\lambda+r^2/(w-\lambda)\) on the circle,
\[
 \frac{1}{2\pi i}\int_{|w-\lambda|=r}(\bar w I-T^*)G(w)\,dw=r^2G(\lambda).
\]
It follows that \(r\norm{G(\lambda)}\le\norm{x}\). For every \(S\in\comm\), the function \(A_\lambda S G(w)\) solves the equation with right-hand side \(A_\lambda Sx\), and its value at \(\lambda\) is \(Sx\). Using the same circle gives
\[
                    r\norm{Sx}\le\norm{A_\lambda Sx}\qquad(S\in\comm).
\]
If \(x\ne0\), \eqref{eq:cyclic} makes \(A_\lambda\) bounded below on \(\HH\). Its range is dense because \(A_\lambda^*\) is injective. Hence \(A_\lambda\) is invertible, contrary to \(\lambda\in\Sigma\).
\end{proof}

\begin{lemma}\label{lem:gauss}
For \(u,s>0\), in the sense of quadratic forms,
\begin{equation}\label{eq:gauss}
 \int_\C e^{-uX_a}\dm(a)\le u^{-1}I,\qquad
 \int_\C (X_a+s^2)^{-2}\dm(a)\le s^{-2}I .
\end{equation}
\end{lemma}
\begin{proof}
Write \(T=R+iS\) with \(R,S\) self-adjoint. For \(a=x+iy\) we have
\(X_a=(R-x)^2+(S-y)^2+C/2\). Insert a weight \(e^{-\tau|a|^2}\), \(\tau>0\), and apply the product formula for bounded operators to
\[
          \left(e^{-u(R-x)^2/N}e^{-u(S-y)^2/N}e^{-uC/(2N)}\right)^N .
\]
Here is a Fourier estimate for this product that keeps the factors in their given order. For a bounded continuous operator field \(F\) set
\[
 \widehat F(p)=\int_{\C}e^{-\tau|a|^2}e^{-i(p_1x+p_2y)}F(a)\dm(a),
                  \qquad p\in\R^2,
\]
and use the same notation for a scalar field \(f\). We start with \(F=I\), \(f=1\). Then \(\norm{\widehat F(p)}\le\widehat f(p)\) for all \(p\), since \(\widehat 1(p)=\tau^{-1}e^{-|p|^2/(4\tau)}\). Left multiplication of \(F\) by a constant contraction preserves the bound.

For \(B=B^*\), replace \(F\) by \(\cos(t(B-xI))F\) and \(f\) by \(\cos(tx)f\). The transform of the new operator field is
\[
 \tfrac12\big(e^{itB}\widehat F(p+te_1)+e^{-itB}\widehat F(p-te_1)\big).
\]
Both multipliers are unitary. The triangle inequality gives the required bound by the transform of the new scalar field. The same argument applies to \(y\). Iterating the \(x\)-step \(m\) times with \(t=\sqrt{2v/m}\) and taking \(m\to\infty\) inserts the factors \(e^{-v(B-xI)^2}\) and \(e^{-vx^2}\), respectively. Indeed the powers of the cosines converge in norm for fixed \(x\) by functional calculus, and the Gaussian weight permits dominated convergence.

Apply these rules from right to left to the displayed product. Each \(e^{-uC/(2N)}\) is a contraction. The resulting scalar field is \(e^{-u|a|^2}\). At \(p=0\) the bound is \(1/(u+\tau)\), independently of \(N\). The product converges in norm at each \(a\) to \(e^{-uX_a}\) by the Lie--Trotter formula. Dominated convergence as \(N\to\infty\), followed by monotone convergence on positive quadratic forms as \(\tau\downarrow0\), proves the first estimate. For the second apply Tonelli's theorem to the quadratic forms in

\[
    (X_a+s^2)^{-2}=\int_0^\infty u e^{-us^2}e^{-uX_a}\,du.
\]
\end{proof}

We record a consequence that will also be used in Section~\ref{sec:local}. On a bounded measurable set \(B\subset\C\), let \(q\) be a bounded strongly measurable vector field and put \(v_t(a)=(X_a+t^2)^{-1}q(a)\). For \(r/2\le t\le r\) and \(f\in L^\infty(B)\),
\begin{equation}\label{eq:resdiff}
 \left\|\int_B f(a)(v_t(a)-v_r(a))\dm(a)\right\|
  \le \frac{r^2-t^2}{t}\norm{f}_\infty\norm{v_r}_{L^2(B;\HH)}
  \le \tfrac32 r\norm{f}_\infty\norm{v_r}_{L^2(B;\HH)} .
\end{equation}
Indeed, \(v_t-v_r=(r^2-t^2)(X_a+t^2)^{-1}v_r\). Pair with a unit vector \(g\), move the resolvent to \(g\) and use Cauchy--Schwarz. The second bound in \eqref{eq:gauss} gives \(\norm{(X_{\cdot}+t^2)^{-1}g}_{L^2(B;\HH)}\le 1/t\).

\begin{proposition}\label{prop:div}
Assume \eqref{eq:cyclic}. If \(x\ne0\) and \(\Omega\) is a bounded open disk meeting \(\Sigma\), then
\begin{equation}\label{eq:div}
          \sum_{n=1}^\infty
          \left(\int_\Omega d_{a,2^{-n}}(x)^2\dm(a)\right)^{1/2}
          =\infty .
\end{equation}
\end{proposition}
\begin{proof}
Suppose the sum is finite. Shrink \(\Omega\) so that it still contains a point \(\lambda\) of \(\Sigma\) and another point of \(\Sigma\) lies outside \(\overline\Omega\). For \(t>0\) set \(z_t(a)=u_{a,t}(x)\). We claim that
\begin{equation}\label{eq:calA}
        \A(f)=\lim_{t\downarrow0}\int_\Omega f(a)z_t(a)\dm(a)
\end{equation}
exists in norm for every \(f\in L^\infty(\Omega)\) and defines a bounded operator into \(\HH\).

Apply \eqref{eq:resdiff} with \(q(a)=A_a^*x\). By \eqref{eq:min}, \(r\norm{z_r(a)}\le d_{a,r}(x)\). Hence for \(r/2\le t\le r\),
\[
 \left\|\int_\Omega f(a)(z_t(a)-z_r(a))\dm(a)\right\|
 \le \tfrac32\norm{f}_\infty
        \left(\int_\Omega d_{a,r}(x)^2\dm(a)\right)^{1/2}.
\]
At \(r=2^{-n}\) the bounds are summable uniformly on the unit ball of \(L^\infty(\Omega)\). Telescoping gives operator norm convergence along the dyadic sequence. The same estimate controls intermediate radii, proving \eqref{eq:calA}.

Choose \(0<d<R\) so that the closed disk of radius \(R\) about \(\lambda\) lies in \(\Omega\). Put
\[
  K=\{a:d\le |a-\lambda|\le R\},\qquad
  f(a)=\frac{(a-\lambda)\mathbf 1_K(a)}{m(K)},\qquad
  G(w)=\A\left(\frac{f(\cdot)}{w-\cdot}\right)\quad(w\notin K).
\]
The quotient is taken to be zero off \(K\). It depends analytically on \(w\) in \(L^\infty(\Omega)\), so \(G\) is analytic on \(\C\setminus K\). Since \(A_a z_t(a)\to x\) with norm at most \(\norm{x}\), dominated convergence yields
\[
  (wI-T)G(w)=\A(f)+\frac{x}{m(K)}\int_K\frac{a-\lambda}{w-a}\dm(a).
\]
The scalar average is \(0\) for \(|w-\lambda|>R\) and \(-1\) for \(|w-\lambda|<d\). Indeed, for \(u=(w-\lambda)/(a-\lambda)\) the quotient is \(1/(u-1)\). Its expansion is \(\sum_{j\ge1}u^{-j}\) in the exterior case and \(-\sum_{j\ge0}u^j\) in the interior case. Angular integration leaves only the constant term. Applying Lemma~\ref{lem:local} at the exterior spectral point gives \(\A(f)=0\). Applying it at \(\lambda\) gives \(\A(f)=x\), a contradiction.

\end{proof}

\section{The determinant at two radii}\label{sec:det}

Fix a unit vector \(e\in\F\) and let \(\xi=De\). Since \(\F=(\ker C)^\perp\), we have \(\xi\ne0\). With the centre \(a\) suppressed, set
\begin{equation}\label{eq:b}
 j_r=\ip{J_re}{e},\qquad B_r=r^2J_r,\qquad
 b_r=r^2j_r=r^2+d_{a,r}(\xi)^2,\qquad k_r=\log\det J_r-\log j_r .
\end{equation}
Set \(\F_0=\F\ominus\C e\). Relative to \(\F=\C e\oplus\F_0\) write
\begin{equation}\label{eq:sch}
 J_r=\begin{pmatrix}
         j_r & j_r\alpha_r^*\\
         j_r\alpha_r& K_r+j_r\alpha_r\alpha_r^*
       \end{pmatrix},\qquad
 \ip{J_r(z,h)}{(z,h)}=j_r|z+\alpha_r^*h|^2+\ip{K_r h}{h},
\end{equation}
where \(\alpha_r\in\F_0\) and \(\alpha_r^*h=\ip{h}{\alpha_r}\). Minimizing in \(z\) gives \(K_r\ge I\), and shows that \(K_r\) increases as \(r\) decreases. Also \(K_r-I\) is trace class. The triangular factorization in \eqref{eq:sch} gives
\begin{equation}\label{eq:K}
                         \det K_r=\det J_r/j_r=\exp k_r ,
\end{equation}
since the two triangular factors with identity diagonal differ from the identity by finite rank nilpotents. When \(\F_0=\{0\}\), the determinant of the empty block is \(1\).

The distinction between a single entry and the determinant already appears in rank two. If \(D(z_1,z_2)=z_1\xi+z_2\eta\) in an orthonormal basis beginning with \(e\), then, with \(H=(Y_a+r^2)^{-1}\),
\[
       K_r=1+\ip{H\eta}{\eta}
             -\frac{|\ip{H\xi}{\eta}|^2}{1+\ip{H\xi}{\xi}} .
\]
In arbitrary rank, \eqref{eq:K} will control the change of this entire block in the order of positive operators.

\begin{lemma}\label{lem:super}
For \((a,w)\in\C^2\), \(w\ne0\), put \(r=|w|\). Then
\[
        V(a,w)=\log\det J_r(a)\quad\text{is harmonic},\qquad
        U(a,w)=-\log b_r(a)\quad\text{is superharmonic}.
\]
Moreover \(U\) is nonincreasing in \(r\) and for \(0<r\le1\),
\begin{equation}\label{eq:logbound}
       -c_0\le U\le\log(1/r^2),\qquad c_0=\log(1+\Lambda).
\end{equation}
\end{lemma}
\begin{proof}
The monotonicity follows from \eqref{eq:min} and \eqref{eq:b}. For the bounds use \(r^2\le b_r\le r^2\det J_r\) and \eqref{eq:det}.

Write \(s=w\bar w\), \(J=J_{\sqrt{s}}(a)\), \(j=\ip{Je}{e}\), and set
\[
           G=(X+s)^{-1},\qquad H=(Y+s)^{-1},\qquad P=D^*GA^*D .
\]
The identities \(X=Y+DD^*\) and \(GA^*=A^*H\) imply
\[
 J^{-1}D^*H=D^*G,\qquad J^{-1}=I-D^*GD,\qquad I-AGA^*=sH .
\]
Indeed \(GD=HDJ^{-1}\) follows by multiplying by \(X+s\). For the Wirtinger derivatives we have \(\partial_aY=A^*\) and \(\partial_{\bar a}X=A\). Differentiating in the indicated order yields
\begin{align*}
 J^{-1}\partial_aJ
     &=-D^*GA^*HD=-D^*G^2A^*D=\partial_sP,\\
 \partial_{\bar a}P
     &=D^*G(I-AGA^*)D=sD^*GHD=-sJ^{-1}\partial_sJ .
\end{align*}
In particular, no interchange of \(G\) and \(H\) is required. Since
\(\partial_{\bar w}(J^{-1}\partial_wJ)=\partial_s(sJ^{-1}\partial_sJ)\), the two derivatives cancel and we get
\begin{equation}\label{eq:pde}
       \sum_{\zeta\in\{a,w\}}\partial_{\bar\zeta}(J^{-1}\partial_\zeta J)=0.
\end{equation}
All derivatives of \(J-I\) exist in trace norm locally off \(w=0\), since \(D\) is Hilbert--Schmidt. Taking the trace in \eqref{eq:pde} and using
\(\partial_\zeta\log\det J=\Tr(J^{-1}\partial_\zeta J)\) gives \(\Delta\log\det J=0\), where \(\Delta\) is the real Laplacian on \(\R^4\).

Multiplying \eqref{eq:pde} on the left by \(J\) and using \(\partial_{\bar\zeta}J=(\partial_\zeta J)^*\) gives
\[
 \frac{j^2}{4}\Delta\log j
   =\sum_{\zeta\in\{a,w\}}\left(
          j\norm{J^{-1/2}(\partial_\zeta J)e}^2
          -|\ip{(\partial_\zeta J)e}{e}|^2\right)\ge0
\]
by Cauchy--Schwarz with \(J^{1/2}e\). Since \(U+\log j=-\log|w|^2\) is harmonic off the plane, \(U\) is superharmonic there.
\end{proof}

The inequality for two radii in Lemma~\ref{lem:det} was obtained by finite-dimensional compression. It also follows from the growth bound alone, by reflection in the second complex variable.

\begin{lemma}\label{lem:reflect}
Suppose \(C\ne0\) and the hypotheses of Theorem~\ref{thm:criterion} hold. Then for every \(a\in\C\) and \(0<r\le R\),
\begin{align}
 r^2\det J_r&\le R^2\det J_R,\label{eq:tworadii}\\
 0\le k_r-k_R&\le\log(b_R/b_r),\qquad K_R\le K_r\le(b_R/b_r)K_R .
 \label{eq:reflect}
\end{align}
\end{lemma}
\begin{proof}
Put \(W(a,w)=-\log|w|^2-V(a,w)\). For \(\lambda>0\), reflect \(w\) in the line \(\Re w=\lambda\) by setting \(w'=2\lambda-\bar w\). The function
\[
       F(a,w)=W(a,w)-W(a,w')
             =\log\frac{|w'|^2}{|w|^2}-V(a,w)+V(a,w')
\]
is harmonic where \(\Re w<\lambda\) and \(w\ne0\), and vanishes on the reflecting hyperplane. We have \(|w'|\ge |w|\), \(|w'|\ge\lambda\) and \(V\ge0\). Thus \(F\ge -V(a,w)\), and \eqref{eq:det} gives \(F\ge 2\log\lambda-c_0\) for \(|w|\le1\).

On the sphere \(|a|^2+|w|^2=B^2\), with \(B>\norm{T}\) and \(w\ne0\), we have
\[
  V(a,w)\le\Tr(J_{|w|}(a)-I)
        \le\frac{\Tr C}{(\max\{|a|-\norm{T},0\})^2+|w|^2}
        \le\frac{\Tr C}{(B-\norm{T})^2}.
\]
The middle bound follows by estimating \(\norm{A_a^*x}\) from below. The last bound uses the reverse triangle inequality in \(\R^2\).

Fix \(\eta>0\) and apply the minimum principle to \(F+\eta\log(B/|w|)\) inside this sphere, with \(\Re w<\lambda\) and \(|w|>\delta\). On the reflecting hyperplane and, for sufficiently small \(\delta\), on \(|w|=\delta\), this function is nonnegative. On the sphere it is bounded below by \(-\Tr C/(B-\norm{T})^2\). Letting first \(\delta\downarrow0\), then \(\eta\downarrow0\), and finally \(B\to\infty\) gives \(F\ge0\). Take \(w=r\) and \(\lambda=(r+R)/2\) for \(r<R\) to obtain \eqref{eq:tworadii}.

By \eqref{eq:K} and \eqref{eq:tworadii},
\[
       \frac{\det K_r}{\det K_R}
       =\frac{\det J_r}{\det J_R}\frac{j_R}{j_r}
       \le\frac{R^2 j_R}{r^2 j_r}=\frac{b_R}{b_r}.
\]
The relative operator \(K_R^{-1/2}K_r K_R^{-1/2}\) dominates \(I\) and differs from it by a trace class operator. Its determinant equals the displayed ratio by multiplicativity, since \(K_R^{-1/2}-I\) is trace class by functional calculus. The product of the eigenvalues above one bounds each such eigenvalue, and the remaining spectrum is contained in \(\{1\}\). This proves both assertions in \eqref{eq:reflect}.
\end{proof}

\section{Dyadic increments at the plane}\label{sec:scales}

The stopping rule will require a bound at every sufficiently small dyadic radius. By \eqref{eq:reflect} it suffices to estimate the individual increments of \(U\). We write \(U(a,r)\) for \(U(a,r+i0)\), using radial symmetry in the second coordinate.

\begin{lemma}\label{lem:increment}
Write \(u=U\). There is a nonnegative \(\theta\in L^1_{\rm loc}(\C,dm)\) such that
\begin{equation}\label{eq:increment}
       \lim_{r\downarrow0}\big(u(a,r/2)-u(a,r)\big)
                       =\theta(a)\log4
                    \quad\text{for almost every }a\in\C.
\end{equation}
If \(\theta\ge c>0\) almost everywhere on a disk \(\Omega\), then on each relatively compact subdisk, uniformly in \(a\),
\begin{equation}\label{eq:lowerpot}
                u(a,r)\ge c\log(1/r^2)-O(1)
                       \qquad(r\downarrow0).
\end{equation}
\end{lemma}
\begin{proof}
We first extend the inequality \(-\Delta u\ge0\) to the plane in the sense of distributions. Local integrability follows from \eqref{eq:logbound}. Take a nonnegative \(\phi\in C_c^\infty(\R^4)\) and a smooth nondecreasing radial cutoff \(\chi_\delta(|w|)\), zero for \(|w|\le\delta\), equal to one for \(|w|\ge2\delta\), with derivative bounded by a constant times \(\delta^{-1}\). Expanding \(\int u\Delta(\chi_\delta\phi)\le0\) and integrating by parts in the term containing \(\Delta\chi_\delta\) gives
\[
 \int u\chi_\delta\Delta\phi
 \le -\int u\nabla\chi_\delta\cdot\nabla\phi
             +\int\phi\nabla u\cdot\nabla\chi_\delta .
\]
The last integral is nonpositive by radial monotonicity. The other integral on the right is \(O(\delta(1+|\log\delta|))\). Letting \(\delta\downarrow0\) proves the distributional inequality.

\smallskip
\noindent\emph{The measure on the plane.}
The positive distribution \(-\Delta u\) is a locally finite measure. Restrict \((-\Delta u)/(4\pi^2)\) to a large bounded ball and denote the restriction by \(\mu\). On any smaller concentric ball we have
\begin{equation}\label{eq:riesz}
 u(a,w)=h(a,w)+\int\frac{d\mu(z,v)}{|a-z|^2+|w-v|^2},
\end{equation}
where \(h\) is harmonic. This follows from the fundamental solution of \(-\Delta\) in four dimensions and Weyl's lemma, or from the local Riesz decomposition \cite{AG}. The identity is pointwise off the plane, where the measure has smooth density. Only continuity of the remainder \(h\) will be used below. Decompose
\(\mu=\mu_0\otimes\delta_0+\mu_1\), with \(\mu_1(\C\times\{0\})=0\). Define \(\theta\) to be the density of the absolutely continuous part of \(\mu_0\) with respect to \(dm\). These local definitions agree on overlaps. It suffices to work on a countable exhaustion by balls.

For the potential \(P_0(a,r)=\int(|a-z|^2+r^2)^{-1}d\mu_0(z)\), let \(s=r^2\). Differentiation of measures gives, for almost every \(a\),
\begin{equation}\label{eq:axial}
 -s\frac{d}{ds}P_0(a,\sqrt s)
       =\int\frac{s}{(|a-z|^2+s)^2}\,d\mu_0(z)
       \longrightarrow\theta(a).
\end{equation}
Indeed, at such points \(\mu_0(B(a,t))/t^2\to\theta(a)\), since \(m(B(a,t))=t^2\). The integral equals
\[
                  \int_0^\infty
                \frac{4st\,\mu_0(B(a,t))}{(t^2+s)^3}\,dt .
\]
On a small interval at zero use \(t=\sqrt{s}\,q\), the boundedness of the density ratios and \(\int_0^\infty 4q^3(1+q^2)^{-3}dq=1\). The remaining integral tends to zero by finiteness of \(\mu_0\). Integrating \eqref{eq:axial} from \(s/4\) to \(s\) with logarithmic measure proves \eqref{eq:increment} for \(P_0\).

If \(\theta\ge c\) almost everywhere on \(\Omega\), choose a fixed \(d>0\) with \(B(a,d)\subset\Omega\) for all \(a\) in the given subdisk, taking the ball in \eqref{eq:riesz} large enough. Then
\[
       P_0(a,r)\ge c\int_{B(a,d)}\frac{\dm(z)}{|a-z|^2+r^2}
                      =c\log(1+d^2/r^2).
\]
The remaining potential is nonnegative and \(h\) is bounded on compact subsets. This proves \eqref{eq:lowerpot}.

\smallskip
\noindent\emph{Comparison with ball averages.}
Fix \(0<\kappa<1/4\), and let \(\mathcal B_r\) be the four-dimensional ball of centre \((a,r)\) and radius \(\kappa r\). For \((a',w')\in\mathcal B_r\) we have
\[
 \norm{(A_{a'}^*x,|w'|x)-(A_a^*x,rx)}_{\HH\oplus\HH}
                  \le \kappa r\norm{x}\le\kappa\norm{(A_a^*x,rx)}_{\HH\oplus\HH}.
\]
Comparing the squared norms and inverting the resulting positive operators gives
\[
 (1+\kappa)^{-2}J_r(a)\le J_{|w'|}(a')\le(1-\kappa)^{-2}J_r(a).
\]
The oscillation of \(\log j\) from its value at the centre is at most \(-2\log(1-\kappa)\). Since \(u+\log j=-\log|w|^2\) is harmonic on \(\mathcal B_r\), the average of \(u\) over \(\mathcal B_r\) differs from \(u(a,r)\) by at most \(-2\log(1-\kappa)\).

\smallskip
\noindent\emph{The measure off the plane.}
The measure \(\mu_1\) is singular with respect to \(dm\otimes\delta_0\). By the differentiation theorem for Radon measures in \(\R^4\) \cite[Theorem~2.12]{Mattila},
\[
 \lim_{t\downarrow0}\frac{\mu_1(B_4((a,0),t))}{t^2}=0
                         \quad\text{for almost every }a\in\C,
\]
since the denominator is exactly the measure of the ball for \(dm\otimes\delta_0\). Fix such a point \(a\), and write \(\rho=(|a-z|^2+|v|^2)^{1/2}\). Denote by \(H_r(z,v)\) the average of the kernel in \eqref{eq:riesz} over \(\mathcal B_r\). Then
\begin{equation}\label{eq:kernel}
  |H_r-H_{r/2}|\le
      \begin{cases}
       c_\kappa/r^2,&\rho\le 2r,\\
       c_1r/\rho^3,&\rho>2r .
      \end{cases}
\end{equation}
The first bound follows by scaling, since the integrals of \(|x|^{-2}\) over translated balls of fixed radius in \(\R^4\) are uniformly bounded. In the second case the kernel is harmonic on both balls. Their averages equal its values at the centres, and the segment joining them stays at distance at least \(\rho/2\) from the pole. Differentiation along the segment gives the stated bound.

For every \(\eta>0\) choose \(d_0>0\) with \(\mu_1(\{\rho\le t\})\le\eta t^2\) when \(0<t\le d_0\). For \(r<d_0/4\), the integral of \(|H_r-H_{r/2}|\) against \(\mu_1\) on \(\rho\le2r\) is at most \(4c_\kappa\eta\). Each annulus \(2^jr<\rho\le 2^{j+1}r\), \(j\ge1\), meeting \(\rho<d_0/2\) contributes at most \(4c_1\eta\,2^{-j}\). On \(\rho\ge d_0/2\) the difference tends uniformly to zero. Letting \(r\downarrow0\) and then \(\eta\downarrow0\) proves that the contribution of \(\mu_1\) to the difference of averages tends to zero.

The average of \(P_0\) equals its value at the centre, since its poles lie on the plane. Its increment has the limit computed above. Both averages of \(h\) tend to \(h(a,0)\) by continuity. Returning from averages of \(u\) to centre values costs at most \(-4\log(1-\kappa)\). Letting \(\kappa\downarrow0\) proves \eqref{eq:increment}.
\end{proof}

A radius is called dyadic if it is an integral power of two.

\begin{corollary}\label{cor:slow}
Under \eqref{eq:det} and \eqref{eq:cyclic}, for every \(\eps>0\) there are a compact set \(E\subset\Sigma\) of positive area and a dyadic radius \(r_0\le1\) such that for all \(a\in E\) and all dyadic \(r\le r_0\),
\begin{equation}\label{eq:slow}
 b_{r/2}(a)\ge e^{-\eps} b_r(a),\qquad
                0\le k_{r/2}(a)-k_r(a)\le\eps .
\end{equation}
\end{corollary}
\begin{proof}
On any disk meeting \(\Sigma\), the essential infimum of \(\theta\) is zero. Otherwise \eqref{eq:lowerpot} would give \(d_{a,r}(\xi)^2\le b_r(a)=O(r^{2c})\) uniformly on a smaller disk still meeting \(\Sigma\), contradicting Proposition~\ref{prop:div}.

We may decrease \(\eps\) so that \(\eps<\log4\). On a bounded set of positive area we have \(\theta\log4<\eps/2\). For almost every point of this set, \eqref{eq:increment} gives the first inequality in \eqref{eq:slow} at all sufficiently small dyadic radii, and \eqref{eq:reflect} gives the second. Such a point belongs to \(\Sigma\), since off \(\Sigma\) the scalar \(j_r\) has a finite positive limit and \(b_{r/2}/b_r\to1/4\). Taking a countable union over the possible starting indices gives a common tail on a set of positive area. Inner regularity gives \(E\).
\end{proof}

\section{Comparison of the Schur complements}\label{sec:schur}

Fix \(0<\eps\le1/10\) and choose \(E,r_0\) as in Corollary~\ref{cor:slow}. In this section all radii are dyadic and at most \(r_0\). Fix \(a\in E\), suppress it in the notation, and recall \eqref{eq:b}--\eqref{eq:K}. We have
\begin{equation}\label{eq:steps}
       4e^{-\eps}j_r\le j_{r/2}\le4j_r,\qquad
              K_r\le K_{r/2}\le e^\eps K_r .
\end{equation}
For the first assertion use \eqref{eq:slow} and \(J_{r/2}\le4J_r\), the latter by spectral calculus. The second follows from \eqref{eq:reflect}.

\begin{proposition}\label{prop:schur}
For \(a\in E\) and \(0<r\le R\le r_0\) dyadic,
\begin{equation}\label{eq:order}
                B_r(a)\le 32\,\frac{b_r(a)}{b_R(a)} B_R(a).
\end{equation}
There is a bounded continuous field \(h\colon E\to\F\), with \(\ip{h(a)}{e}=1\), such that for every such \(R\)
\begin{equation}\label{eq:dual}
                \ip{J_R(a)^{-1}h(a)}{h(a)}\le 32/j_R(a).
\end{equation}
\end{proposition}
\begin{proof}
If \(\F_0=\{0\}\), then \(B_r=b_r I\) and \(h=e\) gives \(\ip{J_R^{-1}h}{h}=1/j_R\). We may therefore assume that \(\F_0\ne\{0\}\).

The comparison must include vectors for which the square in \eqref{eq:sch} vanishes at the larger radius. Insert \(z=-\alpha_R^*u\), \(u\in\F_0\), in \(J_{R/2}\le4J_R\). We obtain
\[
       |(\alpha_{R/2}-\alpha_R)^*u|
                \le 2j_{R/2}^{-1/2}\norm{K_R^{1/2}u}.
\]
At the step from \(2^{-i}R\) to \(2^{-i-1}R\), \eqref{eq:steps} bounds the right-hand side by
\[
           e^{\eps/2}(e^\eps/2)^i j_R^{-1/2}\norm{K_R^{1/2}u}.
\]
The geometric factors sum to less than three. With \(R=r_0\), \(j_R\ge1\) and \(\norm{K_R}\le\norm{J_R}\le 1+\norm{D}^2/r_0^2\). Taking the supremum over unit \(u\) gives uniform convergence of \(\alpha_r\) on \(E\) to some \(\alpha_0\) in the norm of \(\F_0\). For every \(R\) we have
\begin{equation}\label{eq:alpha}
 |(\alpha_r-\alpha_R)^*u|\le 3j_R^{-1/2}\norm{K_R^{1/2}u}
                       \qquad(0\le r\le R),
\end{equation}
including the limit. The field \(h(a)=(1,\alpha_0(a))\) is continuous and bounded on \(E\), since each \(\alpha_r\) is continuous there and the convergence is uniform.

Inverting the triangular factorization in \eqref{eq:sch} now gives
\[
 \ip{J_R^{-1}h}{h}
       = j_R^{-1}+\norm{K_R^{-1/2}(\alpha_0-\alpha_R)}^2
       \le 10j_R^{-1}.
\]
Moreover, \(K_r\le(j_r/j_R)K_R\) by iteration of \eqref{eq:steps}, since \(e^\eps\le4e^{-\eps}\). Write \(z+\alpha_r^*u=(z+\alpha_R^*u)+(\alpha_r-\alpha_R)^*u\). By \eqref{eq:alpha},
\[
 \ip{J_r(z,u)}{(z,u)}
 \le 2j_r|z+\alpha_R^*u|^2
                  +19\frac{j_r}{j_R}\ip{K_Ru}{u}.
\]
Multiplying by \(r^2\) proves \eqref{eq:order}. We have used a common constant of \(32\) in the two estimates for convenience.
\end{proof}

\section{Local corrections and averages for the adjoint equation}\label{sec:local}

For \(a,z\in\C\), \(t>0\) and \(u\in\HH\), using \(u\) itself as a trial vector in \eqref{eq:min} gives
\begin{equation}\label{eq:test}
 d_{z,t}(A_a u)\le (|z-a|+t)\norm{u}.
\end{equation}
This estimate controls the effect of a local correction near its centre. A separate estimate will control the same correction on the other squares.

\subsection{A correction at two radii}

Since \(B_r=r^2I+D^*F_{a,r}D\), the scalar term in \(B_r\) permits the inversion below even when the range of \(D\) is not closed.

\begin{lemma}\label{lem:correct}
Let \(0<r<R\), \(a\in\C\) and \(B_r(a)\le B_R(a)/2\). For every \(x\in\HH\), with \(d=d_{a,r}(x)\), there exist \(g,u\in\HH\) such that
\begin{align}
 \norm{g}&\le5d,\qquad \norm{D^*g}\le2Rd,\qquad \norm{A_a g}\le7Rd,\label{eq:g}\\
 x-g&=A_a u,\qquad \norm{u}\le5d/r.\label{eq:umin}
\end{align}
In particular, for \(z\ne a\) and \(t>0\),
\begin{equation}\label{eq:far}
                 d_{z,t}(g)\le 7\,\frac{R+t}{|z-a|}\,d .
\end{equation}
\end{lemma}
\begin{proof}
Suppress \(a\) and set
\[
          c=(B_R-B_r)^{-1}D^*F_r x,\qquad
          g=F_r(x+Dc)-F_R Dc.
\]
The inverse exists since \(B_R-B_r\ge B_R/2\ge R^2 I/2\). Furthermore,
\(\norm{B_R^{-1/2}D^*F_r^{1/2}}\le1\) by \(D^*F_rD\le B_R\). Therefore
\[
 \norm{B_R^{1/2}c}
 \le\norm{B_R^{1/2}(B_R-B_r)^{-1}B_R^{1/2}}
                  \norm{B_R^{-1/2}D^*F_r x}\le 2d .
\]
In particular \(R\norm{c}\le2d\) and \(d_{a,r}(Dc)\le d_{a,R}(Dc)\le2d\).
Since \(F_t\) is a positive contraction, \(\norm{F_t z}\le d_{a,t}(z)\). This gives \(\norm{g}\le5d\). Also
\[
            D^*g=D^*F_r x-D^*(F_R-F_r)Dc=(R^2-r^2)c .
\]
The spectral bound \(F_tYF_t\le t^2 F_t\) yields
\(\norm{A^*g}\le3rd+2Rd\le5Rd\).
Now \(\norm{Ag}^2=\norm{A^*g}^2+\norm{D^*g}^2\) proves \eqref{eq:g}.

For \eqref{eq:umin} take \(u=u_{a,r}(x+Dc)-u_{a,R}(Dc)\) in the notation of \eqref{eq:min}. Its norm is at most \(3d/r+2d/R\). Finally use \((a-z)g=A_a g-A_z g\), the estimate \(d_{z,t}(A_zg)\le t\norm{g}\) and \eqref{eq:g} to obtain \eqref{eq:far}.
\end{proof}

\subsection{Averages of approximate solutions}

Let \(a\in E\), and let \(h(a)\) be given by Proposition~\ref{prop:schur}. Define
\[
          y_t(a)=(X_a+t^2)^{-1}D h(a),\qquad t>0 .
\]
By the identities in Lemma~\ref{lem:super},
\begin{equation}\label{eq:adj}
       y_t=(Y_a+t^2)^{-1}D J_t^{-1}h,\qquad D^*y_t=h-J_t^{-1}h .
\end{equation}
For \(t\le r_0\) dyadic, \eqref{eq:dual} yields
\begin{equation}\label{eq:energy}
 \begin{split}
      \norm{A_a^*y_t}^2+t^2\norm{y_t}^2
         &=\ip{(J_t-I)J_t^{-1}h}{J_t^{-1}h}\\
         &\le \ip{J_t^{-1}h}{h}\le 32/j_t .
 \end{split}
\end{equation}
Consequently \(\norm{y_t(a)}\le\sqrt{32/b_t(a)}\). Since \(J_t\ge I\) and \(j_t\to\infty\) uniformly on \(E\) by \eqref{eq:steps}, we have, uniformly on \(E\) along dyadic radii,
\begin{equation}\label{eq:uniform}
                D^*y_t-h\longrightarrow0,\qquad A_a^*y_t\longrightarrow0 .
\end{equation}
We shall integrate \(y_t\) over squares before taking its limit.

\begin{lemma}\label{lem:average}
Let \(Q\) be a square with dyadic side length \(\ell\le r_0\). Suppose \(b_\ell(a)\ge m_Q>0\) for \(a\in E\cap Q\). For any measurable \(f\) with \(|f|\le1\) on \(E\cap Q\), the following norm limit exists along dyadic \(t\downarrow0\), and satisfies
\begin{equation}\label{eq:avg}
 Z_f(Q)=\lim_{t\downarrow0}\frac1{m(Q)}
              \int_{E\cap Q} f(a)y_t(a)\dm(a),\qquad
               \norm{Z_f(Q)}\le c_2 m_Q^{-1/2}
\end{equation}
with an absolute constant \(c_2\). Write \(Z(Q)=Z_1(Q)\). For \(a_Q\in Q\),
\begin{equation}\label{eq:adjmean}
  \ip{\xi}{Z(Q)}=\frac{m(E\cap Q)}{m(Q)},\qquad
  \norm{A_{a_Q}^*Z(Q)}\le\sqrt2\,\ell c_2 m_Q^{-1/2}.
\end{equation}
\end{lemma}
\begin{proof}
For \(r=\ell 2^{-k}\), \(k\ge0\), we have \(\norm{y_r(a)}\le\sqrt{32/m_Q}\,e^{k\eps/2}\) on \(E\cap Q\) by \eqref{eq:slow} and \eqref{eq:energy}. Apply \eqref{eq:resdiff} with \(B=E\cap Q\), \(q(a)=Dh(a)\) and \(t=r/2\). Since \(m(Q)=\ell^2/\pi\),
\[
 \frac{1}{m(Q)}\left\|\int_{E\cap Q} f(a)(y_{r/2}(a)-y_r(a))\dm(a)\right\|
 \le \frac{3}{2}\sqrt{\frac{32\pi}{m_Q}}
                   \left(\frac{e^{\eps/2}}{2}\right)^k .
\]
The average at the initial radius \(\ell\) has norm at most \(\sqrt{32/m_Q}\). Summing the series gives \eqref{eq:avg} with \(c_2=21\sqrt{32}\), since \(1+(3\sqrt\pi/2)/(1-e^{\eps/2}/2)<21\) for \(\eps\le1/10\).

For the first identity in \eqref{eq:adjmean} use \(\xi=De\), \eqref{eq:uniform} and \(\ip{e}{h(a)}=1\). For the second, write
\[
         A_{a_Q}^*y_t(a)=A_a^*y_t(a)+(\bar a_Q-\bar a)y_t(a).
\]
The first term tends to zero uniformly on \(E\). Apply \eqref{eq:avg} to \(f(a)=(\bar a_Q-\bar a)/(\sqrt2\,\ell)\) for the second.
\end{proof}

We take \(Z(Q)=0\) when \(E\cap Q\) is empty. Every square of positive dyadic side \(\ell\le r_0\) admits the lower bound \(m_Q=\ell^2\). If \(\mathcal P\) is a finite partition of \(Q\) into such squares, then
\begin{equation}\label{eq:consistent}
                     Z(Q)=\sum_{P\in\mathcal P}\frac{m(P)}{m(Q)}Z(P)
\end{equation}
by additivity of the integrals before passage to the limit. For the partitions below we need a better lower bound than \(\ell^2\), since the side lengths may decrease arbitrarily rapidly.

\section{Selection of separated squares}\label{sec:select}

Two requirements govern the choice of the squares. At each new centre the operator \(B_r\) must decrease enough for Lemma~\ref{lem:correct} to apply. At the same time \(b_r\) must retain a fixed fraction of its previous value so that the averages in Lemma~\ref{lem:average} remain controlled. We first stop at a radius satisfying both requirements, then select a separated subfamily.

\subsection{Parameters and the stopping rule}

We give explicit choices to keep track of the order of the parameters. Set
\[
 \begin{gathered}
    \tau=1/128,\qquad \omega=\tau/16,\qquad L=\omega^{-1/2},\\
    q=128,\qquad M=q^2,\qquad \delta=\beta=M^{-5},\qquad \lambda=\delta\beta .
 \end{gathered}
\]
Here \(M\) is the number of children selected per square. The factor \(\delta\) determines an outer radius from the side of the parent, and \(\beta\) determines the side of a child from its stopping radius. With \(\eps=10^{-3}\) we have
\begin{equation}\label{eq:parameters}
 L^2=2048<M=16384,\qquad \eps\log_2(1/\lambda)=0.14<\log2 .
\end{equation}
Use this \(\eps\) in Corollary~\ref{cor:slow} and Proposition~\ref{prop:schur}. All squares are half-open, with sides parallel to the coordinate axes. Write \(\ell_Q\) for the side of \(Q\). Choose a square \(Q_0\) with \(m(E\cap Q_0)>0\) and dyadic side \(\ell_0\) so small that
\begin{equation}\label{eq:initial}
  \ell_0\le r_0,\qquad
  8\delta M\ell_0<\norm{\xi}.
\end{equation}
Such a square exists since \(m(E)>0\) and the squares at each fixed dyadic scale form a countable partition of the plane. Fix \(a_{Q_0}\in E\cap Q_0\). Since \(\norm{D^*\xi}\ge|\ip{D^*\xi}{e}|=\norm{\xi}^2\), the second inequality implies \(8\delta M\ell_0\norm{\xi}<\norm{D^*\xi}\). We use this strict inequality in Section~\ref{sec:end}.

Given a square \(Q\), put \(\ell=\ell_Q\) and \(R=\delta\ell\). Start with its dyadic subsquares of side \(\beta R\). For each piece \(P\) inspected in the subdivision put \(r_P=\ell_P/\beta\). Stop on \(P\) if it misses \(E\). If it meets \(E\), stop precisely when there exists a point \(a_P\in E\cap P\) such that
\begin{equation}\label{eq:stop}
                     b_{r_P}(a_P)\le\tau b_R(a_P).
\end{equation}
In that case fix one such point as its centre for the estimates below. If \(P\) meets \(E\) and the test fails at every point of \(E\cap P\), divide \(P\) into its four dyadic children and continue, keeping \(R\) fixed. This gives a finite partition \(\Pi(Q)\). Indeed, \(b_r(a)\downarrow0\) as \(r\downarrow0\) by injectivity of \(Y_a\) and \eqref{eq:b}. For fixed \(r>0\) the function \(a\mapsto b_r(a)\) is continuous. Dini's theorem gives uniform convergence on the compact set \(E\), whereas \(b_R(a)\ge R^2\).

\begin{lemma}\label{lem:stop}
For every \(P\in\Pi(Q)\) we have \(\ell_P\le\lambda\ell_Q\). If \(E\cap P\ne\varnothing\), then \(r_P<R\) and
\begin{equation}\label{eq:stopped}
   B_{r_P}(a_P)\le \tfrac12 B_R(a_P),\qquad
   b_{\ell_P}(a)\ge\omega b_{\ell_Q}(a)\quad(a\in E\cap P).
\end{equation}
\end{lemma}
\begin{proof}
The side length bound follows from the initial subdivision. A piece meeting \(E\) cannot stop at the initial radius \(R\). At its stopping radius \eqref{eq:order} and \eqref{eq:stop} give the first inequality since \(32\tau=1/4\).

Fix any \(a\in E\cap P\). The immediate dyadic parent of \(P\) in this subdivision met \(E\) and did not stop. Thus its test failed at \(a\) itself, so \(b_{2r_P}(a)>\tau b_R(a)\). Since \(\delta=\beta=2^{-70}\), there are \(70\) halvings from \(\ell_Q\) to \(R\) and \(71\) from \(2r_P\) to \(\ell_P\). Applying \eqref{eq:slow} on these two intervals gives
\[
 b_{\ell_P}(a)\ge e^{-71\eps}b_{2r_P}(a)
 >\tau e^{-71\eps}b_R(a)\ge\tau e^{-141\eps}b_{\ell_Q}(a)
 \ge\omega b_{\ell_Q}(a).
\]
The number of subdivisions before the test succeeds does not enter this bound.

\end{proof}

\subsection{One level of the selection}

Identify \(Q\) with \([0,1)^2\) by translation and rescaling. Let \(d_Q\ge140\) be the largest depth of a piece of \(\Pi(Q)\) relative to \(Q\). Consider the finite set
\[
 \mathcal G_Q=\{2^{-d_Q}(k,l):0\le k,l<2^{d_Q},\ k,l\in\mathbb Z\}.
\]
Each piece \(P\) contains exactly \(4^{d_Q}m(P)/m(Q)\) points of this set, by dyadic alignment and the half-open convention. Translate the grid
\[
                    (i/q,j/q),\qquad 0\le i,j<q ,
\]
by a common vector in \(\mathcal G_Q\), reducing each coordinate modulo one. For each pair \((i,j)\) this translation parametrizes \(\mathcal G_Q\) bijectively, since \(q\) divides \(2^{d_Q}\). Take as children of \(Q\) the pieces of \(\Pi(Q)\) containing the translated points. The distance between any two points is at least \(\ell_Q/q\) in the original coordinates. Since each piece has diameter at most \(\sqrt2\lambda\ell_Q\), there are \(M\) distinct children, and any two have closures at distance at least \(\ell_Q/(2q)\). This prescription applies also to squares disjoint from \(E\).

Write \(\Q_0=\{Q_0\}\), and let \(\Q_n\) be the family at level \(n\) after \(n\) such selections. It contains \(M^n\) squares. Iterating \eqref{eq:stopped} along the ancestors of \(Q\in\Q_n\) gives
\[
                 b_{\ell_Q}(a)\ge\ell_0^2\omega^n
                           \qquad(a\in E\cap Q).
\]
Consequently, for \(H_0=c_2/\ell_0\), Lemma~\ref{lem:average} yields
\begin{equation}\label{eq:level}
 \norm{Z(Q)}\le H_0L^n,\qquad
        \norm{A_{a_Q}^* Z(Q)}\le\sqrt2\,\ell_Q H_0L^n
                  \quad(Q\in\Q_n,\ E\cap Q\ne\varnothing).
\end{equation}
The first bound holds for all squares, since the other averages are zero.

\begin{proposition}\label{prop:selection}
There is a sequence of selections for which
\[
                   W_n=M^{-n}\sum_{Q\in\Q_n} Z(Q)
\]
converges in norm to a vector \(y\) for which \(\ip{\xi}{y}\) is real and
\(\ip{\xi}{y}\ge m(E\cap Q_0)/(2m(Q_0))>0\).
\end{proposition}
\begin{proof}
Fix all choices through level \(n\). For this step alone, translate the grids independently in the \(M^n\) parents, using the uniform distribution on each finite set \(\mathcal G_Q\). Denote expectation over this finite collection of translations by \(\E\). For each parent \(Q\), let
\(V_Q=M^{-1}\sum_{P\text{ child of }Q}Z(P)\).
Each translated point is uniform on \(\mathcal G_Q\), so the probability that it lands in \(P\in\Pi(Q)\) is \(m(P)/m(Q)\). By \eqref{eq:consistent}, \(\E V_Q=Z(Q)\). Independence is used only between distinct parents. The centred vectors \(V_Q-Z(Q)\) have zero cross terms in expectation, and
\[
 \E\norm{V_Q-Z(Q)}^2\le\E\norm{V_Q}^2\le H_0^2L^{2(n+1)}.
\]
It follows that \(\E W_{n+1}=W_n\) and
\begin{equation}\label{eq:variance}
 \E\norm{W_{n+1}-W_n}^2
  = M^{-2n}\sum_{Q\in\Q_n}\E\norm{V_Q-Z(Q)}^2
  \le H_0^2 L^{2(n+1)}M^{-n}.
\end{equation}

Set \(s_n=H_0L(L/\sqrt M)^n\) and \(S=\sum_{n\ge0}s_n<\infty\) by \eqref{eq:parameters}. For every choice let \(\gamma_n=\ip{\xi}{W_n}\). By \eqref{eq:adjmean}, \(0\le\gamma_n\le1\) and \(\gamma_0=m(E\cap Q_0)/m(Q_0)>0\). Put \(\nu=\gamma_0/(2S)\). By \eqref{eq:variance} and Cauchy--Schwarz,
\[
 \E\left(\gamma_{n+1}-\nu\norm{W_{n+1}-W_n}\right)
                      \ge \gamma_n-\nu s_n .
\]
There are only finitely many possible families of children of the current parents. Choose one for which the expression inside the expectation is at least the right-hand side. Repeating this choice one level at a time gives, for every \(N\ge1\),
\[
        \gamma_N\ge \gamma_0-\nu\sum_{n=0}^{N-1}s_n
                      +\nu\sum_{n=0}^{N-1}\norm{W_{n+1}-W_n}
              \ge \frac{\gamma_0}{2}
                      +\nu\sum_{n=0}^{N-1}\norm{W_{n+1}-W_n}.
\]
Since \(\gamma_N\le1\), the increments are absolutely summable. The norm limit \(y\) satisfies the asserted lower bound.
\end{proof}

\section{Orthogonality to a commutant orbit}\label{sec:end}

We construct vectors \(v_n\) using the squares just selected. The estimates in the next lemma apply to every choice of the translations. Put \(\Q_n^+=\{P\in\Q_n:E\cap P\ne\varnothing\}\). For \(P\in\Q_n^+\), \(n\ge1\), let \(R_P=\delta\ell_Q\), where \(Q\in\Q_{n-1}\) is the selected parent. Recall that \(r_P=\ell_P/\beta\). Starting with \(v_0=\xi\), set
\[
         d_n=\max_{P\in\Q_n^+}d_{a_P,r_P}(v_{n-1}),\qquad
         v_n=v_{n-1}-\sum_{P\in\Q_n^+}g_P ,
\]
where \(g_P\) is the correction in Lemma~\ref{lem:correct} for \(v_{n-1}\) at \(a_P\) with radii \(r_P,R_P\). Lemma~\ref{lem:stop} ensures its applicability. An empty maximum is taken to be zero.

\begin{lemma}\label{lem:decay}
Put
\begin{equation}\label{eq:rho}
             \rho=28\left(\beta+\frac{qM\delta}{1-M\lambda}\right).
\end{equation}
For \(n\ge1\), \(S\in\Q_n^+\), \(z\in S\) and \(0<t\le\ell_S\), one has
\begin{equation}\label{eq:decay}
                d_{z,t}(v_n)\le\rho d_n .
\end{equation}
In particular \(d_{n+1}\le\rho d_n\).
\end{lemma}
\begin{proof}
For the correction on \(S\), \eqref{eq:umin} and \eqref{eq:test} give
\[
       d_{z,t}(v_{n-1}-g_S)
              \le 5(\sqrt2+1)\frac{\ell_S}{r_S}d_n
              =5(\sqrt2+1)\beta d_n .
\]
For \(P\in\Q_n^+\) distinct from \(S\), let \(Q\) be their last common ancestor, at level \(j<n\). The separation of its children and the decrease of side lengths give
\[
 |z-a_P|\ge\ell_Q/(2q),\qquad
 R_P\le\delta\lambda^{n-j-1}\ell_Q,\qquad
 t\le\lambda^{n-j}\ell_Q.
\]
Since \(\lambda\le\delta\), \eqref{eq:far} implies
\(d_{z,t}(g_P)\le28q\delta\lambda^{n-j-1}d_n\).
There are at most \(M^{n-j}\) choices of \(P\) for each \(j\). The sum over the other squares is therefore bounded by
\[
              28q\delta d_n\sum_{i=1}^n M^i\lambda^{i-1}
                     \le\frac{28qM\delta}{1-M\lambda}\,d_n .
\]
This proves \eqref{eq:decay}. For any child \(P\) of \(S\) meeting \(E\), take \(z=a_P\) and \(t=r_P\le\delta\ell_S\). Every square at level \(n+1\) meeting \(E\) has such a parent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
By our choices, \(M\rho\le28(M^{-4}+2qM^{-3})<1/2\), and \(L\rho<1/2\) as well. Since \(d_1\le\norm{\xi}\), Lemmas~\ref{lem:correct} and~\ref{lem:decay} imply
\begin{align}
 \sum_{n\ge1}\norm{v_n-v_{n-1}}
    &\le 5\norm{\xi}\sum_{n\ge1}M^n\rho^{n-1}<\infty,\label{eq:normlimit}\\
 \sum_{n\ge1}\norm{D^*(v_n-v_{n-1})}
    &\le \frac{2\delta\ell_0 M\norm{\xi}}{1-M\rho} .\label{eq:survive}
\end{align}
The second estimate uses \(R_P\le\delta\ell_0\). By \eqref{eq:initial} and \(M\rho<1/2\) the right-hand side of \eqref{eq:survive} is less than \(\norm{D^*\xi}/2\). In particular \(v=\lim_n v_n\) exists in norm and \(D^*v\ne0\).

Fix the sequence of selections given by Proposition~\ref{prop:selection}, so \(W_n\to y\ne0\) in norm. For \(x,z\in\HH\), \(S\in\comm\), \(a\in\C\) and \(\ell>0\), we have
\begin{equation}\label{eq:pair}
    |\ip{Sx}{z}|
       \le\norm{S}d_{a,\ell}(x)
                 \big(\norm{z}+\ell^{-1}\norm{A_a^*z}\big).
\end{equation}
Indeed, \eqref{eq:min} gives \(x=w+A_a u\) with \(\norm{w}\le d_{a,\ell}(x)\) and \(\ell\norm{u}\le d_{a,\ell}(x)\). Commute \(S\) past \(A_a\) and pair with \(z\).

For \(n\ge1\) and each \(Q\in\Q_n^+\), Lemma~\ref{lem:decay} gives \(d_{a_Q,\ell_Q}(v_n)\le\rho^n\norm{\xi}\). Use \eqref{eq:pair} with \(x=v_n\), \(z=Z(Q)\), \(a=a_Q\), \(\ell=\ell_Q\), and apply \eqref{eq:level}. The terms from squares missing \(E\) vanish. Averaging over the level gives
\[
     |\ip{Sv_n}{W_n}|
        \le (1+\sqrt2)\norm{S}\norm{\xi}H_0(\rho L)^n .
\]
The choices of both sequences are independent of \(S\). Passing to the limit gives \(\ip{Sv}{y}=0\) for every \(S\in\comm\). Hence
\[
             \{0\}\ne\overline{\comm v}\subseteq y^\perp\ne\HH ,
\]
contrary to \eqref{eq:cyclic}. This proves Theorem~\ref{thm:criterion} and completes the proofs of Theorems~\ref{thm:hyper} and~\ref{thm:main}.
\end{proof}

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}
\begingroup\small
\noindent\textbf{Funding.} Daniel Kmita was financed in part by the Coordena\c{c}\~ao de Aperfei\c{c}oamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001. Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par
\smallskip
\noindent\textbf{Competing interests.} The authors declare that they have no competing interests.\par
\smallskip
\noindent\textbf{Data and code availability.} This work uses no empirical data. The Lean 4.37.1 sources, scripts and logs described in Appendix~\ref{sec:formal} are archived on Zenodo (version~1.1.0, \mbox{\doi{10.5281/zenodo.25543118}}). \href{https://github.com/CarlosLizamaChile/hyponormal-lean-palomar/tree/31f563e93319899638d499d050635dd73d915e56}{\mbox{GitHub commit \texttt{31f563e93319}}} contains the same files under the Apache License~2.0. Palomar records the verification of Theorems~\ref{thm:main}, \ref{thm:hyper} and~\ref{thm:criterion} in \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-22-000161&version=1}{\mbox{PALOMAR-2026-12-22-000161 v1}}.\par
\smallskip

\noindent\textbf{AI USE DECLARATION.}
The authors selected the problem and directed the investigation. OpenAI's ChatGPT contributed extensively to the mathematical arguments and to the writing of the manuscript. Its contributions included the formulation in terms of the commutant and rational cyclicity (Sections~1 and~2), the compression argument for the determinant bounds (Section~2), the divergence argument for the local equation (Section~3), the differential identity and reflection argument (Section~4), the potential estimates for dyadic increments (Section~5), and the comparison of Schur complements (Section~6). It also contributed to the local corrections and adjoint averages (Section~7), the selection of separated squares (Section~8), and the construction of the orthogonal pair (Section~9). ChatGPT assisted with the literature review and the discussion of earlier proofs in Section~1. It generated the Lean sources and verification scripts, ran the checks, and assisted in comparing the formal and written arguments (Appendix~\ref{sec:formal}). The authors take full responsibility for the mathematics and for the accuracy of the references.\par
\endgroup

\appendix
\section{Formal statements and proof dependencies}\label{sec:formal}

Version 1.1.0 of the supplement uses Lean 4.37.1 \cite{Lean} and the revision of Mathlib \cite{Mathlib} specified in \texttt{lake-manifest.json}. The file \texttt{Challenge.lean} imports only Mathlib. Its three \texttt{by sorry} placeholders mark the statements in Table~\ref{tab:lean} for comparison. The file \texttt{Solution.lean} defines the same predicates and proves the three statements without importing \texttt{Challenge.lean}.

\begin{table}[htbp]
\centering
\small
\caption{The three main theorems and their Lean declarations.}\label{tab:lean}
\smallskip
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll>{\raggedright\arraybackslash}p{0.54\linewidth}@{}}
\toprule
Result & Lean declaration & Mathematical content\\
\midrule
Theorem~\ref{thm:main} & \texttt{Review.theorem11} & A closed invariant subspace with a nonzero member and a vector outside it.\\
\addlinespace[4pt]
Theorem~\ref{thm:hyper} & \texttt{Review.theorem12} & One pair for all commuting operators and hyperinvariance of \(\overline{\comm v}\) for the resulting \(v\).\\
\addlinespace[4pt]
Theorem~\ref{thm:criterion} & \texttt{Review.theorem21} & The determinant criterion for a factor \(D\) with \mbox{\(DD^*=C\)}, using finite sections.\\
\bottomrule
\end{tabular*}
\end{table}

\noindent\emph{Conventions.}
The formal statements express hyponormality as \(\norm{T^*x}\le\norm{Tx}\) for every \(x\). The file \texttt{Dictionary.lean} proves the equivalence with the operator inequality and the spectral test for rational denominators. Mathlib takes the inner product to be linear in its second argument. This conjugates the scalar in the orthogonality assertion and preserves its vanishing.

\smallskip
\noindent\emph{The determinant.}
The formal criterion uses diagonal summability of \(C\ge0\) in one Hilbert basis and the finite-section limit in Section~\ref{sec:criterion}. For the canonical factor \(D=C^{1/2}|_{\overline{\ran C}}\), see \texttt{Hyponormal.Article.theorem\_2\_1} in \texttt{FullStatements.lean}. Lean identifies \(\det J_r\) with the supremum of the finite compression determinants and their limit along the finite subsets of any Hilbert basis, ordered by inclusion. The proof allows uncountable bases. The growth bound forces \(\Lambda\ge0\) since \(\det J_r\ge1\).

\smallskip
\noindent\emph{How the proofs differ.}
The formal proofs of Theorems~\ref{thm:main} and~\ref{thm:hyper} use the two-radius estimate of Lemma~\ref{lem:det} in the rationally cyclic case and a scalar argument in rank one. The general criterion is proved separately. For the logarithmic derivative in Section~\ref{sec:det}, the formal proof passes to the limit in finite-dimensional tangent inequalities for \(\log\det\). For the increment limit in Section~\ref{sec:scales}, it regularizes the Newton kernel to obtain a continuous remainder.

\smallskip
\noindent\emph{Guide to the proofs.}
The file \texttt{CONCORDANCE.md} lists the formal counterparts of the seventeen numbered results. For Lemma~\ref{lem:gauss} and Proposition~\ref{prop:div}, see \texttt{HeatBound.lean} and \texttt{Cutoff.lean}. The selection uses \(\eps=10^{-3}\). For each stopped square meeting \(E\), \texttt{ActiveLeaf.lean} uses \eqref{eq:stop} at a chosen point and its failure throughout the intersection of the parent with \(E\). This gives the uniform lower bound in \eqref{eq:stopped}. In \texttt{BoxGrid.lean} a finite label records the initial mesh square and its finer location. The resulting multiplicities recover the area weights in \eqref{eq:consistent}. The two norm limits are linked in \texttt{Bridge.lean} and \texttt{LocalTree.lean}.

\smallskip
\noindent\emph{Reproduction.}
After fetching the dependencies as described in the supplement, run the following commands in the project directory.
\begin{verbatim}
lake build Solution Challenge
lake env lean --stdin < scripts/axioms.lean.in
\end{verbatim}
The three warnings about \texttt{sorry} concern only \texttt{Challenge.lean}. The second command imports only \texttt{Solution} and reports that each proof depends on precisely the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. To compare the two exports with \texttt{con-ron}, use the script \texttt{scripts/compare-exports.sh}. Identifying the formal statements with those in the paper requires a separate mathematical reading.

\begingroup\small
\pdfbookmark[1]{References}{bib}

\endgroup

\end{document}